\pdfoutput=1
\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{xcolor}
\definecolor{ink}{HTML}{113E57}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,bookmarksnumbered=true]{hyperref}
\usepackage{bookmark}
\hypersetup{pdftitle={A 5/2 Gate Lower Bound for Sparse MCSP over the De Morgan Basis},pdfauthor={Yan Ru Pei},pdfkeywords={Minimum Circuit Size Problem, De Morgan circuits, gate elimination, random restrictions, one-sided error}}
\newtheorem{theorem}{Theorem}[section]

\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}

\numberwithin{equation}{section}
\newcommand{\E}{\mathbb{E}}
\newcommand{\mcsp}{\mathsf{MCSP}}
\newcommand{\F}{\mathbb{F}}

\makeatletter\g@addto@macro\bfseries{\boldmath}\makeatother
\title{\color{ink}A 5/2 Gate Lower Bound for Sparse MCSP\\over the De Morgan Basis}
\author{Yan Ru Pei\\[3pt]\small\href{mailto:yanrpei@gmail.com}{\texttt{yanrpei@gmail.com}}}
\date{December 2026\\[3pt]\small\strut\href{https://doi.org/10.5281/zenodo.25695021}{https://doi.org/10.5281/zenodo.25695021}}
\begin{document}
\maketitle
\begin{abstract}
Let $N=2^n$ be the length of a Boolean truth table. For $n^2\le s$ and
$s\log_2 s=o(N)$, deciding whether the table has a circuit of size at most
$s$ requires at least $(5/2-o(1))N$ binary AND and OR gates, allowing free
negations and unrestricted reuse. The same lower bound holds for worst-case
size with perfect rejection above a threshold $S\ge s$, where
$S\log_2 S=o(N)$, and success at least $2^{-o(u)}$ on every table of cost
at most $s$, where $u=\min\{s/n,\sqrt{s\log_2 s}\}$.
The proof traces the other operands of gates reading single-use inputs.
These paths force extra fanout, compensating for the small number of gates
deleted when such an input is fixed. A sequence of restrictions preserves
enough accepted tables for the count to apply repeatedly.
\end{abstract}

\section{Introduction}

A truth table of length $N$ describes a function of just $\log_2 N$ bits.
The Minimum Circuit Size Problem asks how many gates suffice to compute that
function. We study the cost of the circuit that answers this question after
receiving all $N$ bits. For sparse size thresholds it must accept very few
words, but these words realize many local patterns. The cost of reading an
input bit only once is central to the resulting lower bound.

\paragraph{Models.}
Put $N=2^n$ and index the positions by $\{0,1\}^n$. The \emph{inner} cost of
a word $x$ is the least number of gates computing its function on an
$n$-bit address. We allow binary AND and OR, unary NOT and constants, charging
one gate each. Inputs and fanout are free. The conclusions also hold if the
inner basis permits all binary Boolean operations at unit cost.
An \emph{outer} circuit has $N$ inputs, a single output, binary AND and OR
gates, arbitrary fanout, and free constants and negations on edges and output.
All circuits are acyclic and nonuniform. Size counts the outer binary gates.
In particular an outer XOR is not a primitive gate.

\begin{theorem}\label{thm:main}
Let $n^2\le s=s(n)\le S=S(n)$ be integer thresholds with
$S\log_2 S=o(N)$, and let $u=\min\{s/n,\sqrt{s\log_2 s}\}$.
Suppose a distribution of outer circuits rejects every table of inner
cost $>S$ almost surely. Suppose also that every table of cost $\le s$
is accepted with probability at least $2^{-p(n)}$, where $p(n)=o(u)$.
Then the supremum of the circuit sizes in its support is at least
$(5/2-o(1))N$.
For each fixed $\lambda<5/2$ there is a $c>0$ along these schedules
such that success at least $2^{-cu}$ already forces size at least
$\lambda N$ for all sufficiently large $n$.
\end{theorem}

\begin{corollary}\label{cor:exact}
For $s\ge n^2$ and $s\log_2 s=o(N)$, the exact predicate $\mcsp_s$
testing inner cost at most $s$ requires $(5/2-o(1))N$ outer gates.
\end{corollary}
\begin{proof}
Set $S=s$, $p=0$ and take a point mass.
\end{proof}

At $s=n^2$ one has $u=n$. Thus even success $2^{-\sqrt n}$ suffices
in the theorem. For $s<S$ the outcome on a table of cost in $(s,S]$ is unrestricted.

\paragraph{Comparison and approach.}
Wittcop~\cite{wittcop} uses local gate elimination for a near-$2N$ bound
at a linear cutoff. Artsemyeu~\cite{art}, Theorem~1, obtains
$(2+1/105)N-O(s\log(n+s+1))$ for De Morgan circuits charging NOT and
constant gates, with cutoffs starting at $12n+8$. His proof counts requests
in a forest and uses quadratic probes. Cappello~\cite[Theorem 1]{cap} improves
the coefficient to $37/18$ in that charged model, starting at $4n+1$,
by pairing complementary affine tables. Thistlethwaite~\cite{thist},
Theorem~1.1 and Corollaries~1.3--1.4, obtains coefficients below
$2+(\log_2 7-2)/14$ in a range including $s=n^2$, allowing \emph{all}
binary outer gates. His argument uses inexpensive restrictions that leave a
supply of accepted completions. We use this restriction principle and a
different count specific to signed AND and OR. Our lower cutoff is larger
than some cutoffs in these works. The conclusion for rare success still
requires perfect rejection on the negative side.

To see how the coefficient arises, consider a smallest circuit on $m$ live
bits after some restrictions, and write $G$ for its size. Most bits with two
uses can be credited with three gate deletions on average when pinned.
A single-use bit can cost much less to pin. We prove that their number $X$
is at most $G-2m+o(N)$, by following the circuitry that enables a signal
from each such input to reach a reused gate. This gives a first-order
deletion rate of at least $5m-G$. This lower estimate exceeds $G$ precisely when
$G/m<5/2$. We give the deterministic count first, then justify the
restrictions and the success probability needed to iterate it.

\section{Where a single-use input spends gates}

Consider a sequence of nonempty accepted sets on $m=\Omega(N)$ live bits,
$m\le N$. Write $H$ for their cardinality and suppose $\log_2 H=o(N)$.
Assume there is a probability law on each accepted set that is
\emph{locally uniform} in the following asymptotic sense. For each fixed
$j$, the maximum total variation distance of a $j$-coordinate marginal
from uniform tends to zero. The maximum ranges over choices of distinct
coordinates. The law need not be uniform on its support.

We adapt the same-input normalization, excess count and inactive-input
argument of Thistlethwaite~\cite[Eq.~(1) and Sections~6.1--6.3]{thist}.
The additional step traces simultaneous routes backwards from the first
two sibling positions.

Take a minimum-size circuit recognizing the set. Throughout the static and deletion lemmas assume $G=O(N)$. Trim dead gates, propagate constants, absorb signs
into edges, and give the gates topological numbers starting at one. Inputs
have number zero. Among minimum circuits with such numberings choose one
minimizing the sum of source numbers over all operand positions. The
predicate is neither constant nor a literal for large $N$, by nonemptiness
and sparsity. A gate cannot have both operands from the same source,
since it could be bypassed or made constant.

A literal input of an AND has a \emph{passing} value, namely one, on which
the result copies the other operand. For OR the passing value is zero.
The other value \emph{forces} a constant. These conventions include the
incoming signs. Two gates directly reading a bit $x$ cannot be adjacent.
Indeed, if the earlier feeds the later, specialize that occurrence of
the earlier gate to the value of $x$ that passes at the later gate.
This gives a constant or a signed operand with smaller source number.
That operand may itself depend on $x$. On the opposite setting the
later gate ignores the replacement. The operation decreases size or the
tie-breaking sum.

Let $W$ count raw operand positions fed by inputs. For each nonoutput
gate $v$ let $f_v$ be its fanout and let $S_f=\sum_v(f_v-1)$ be the surplus.
Write $X$ for the number of inputs occurring once, and $Z$ for the number
of these whose immediate gate has fanout one. Counting incoming edges and
allowing at most $\log_2 H$ unused input bits gives
\begin{equation}\label{eq:wire}
 G+1=W+S_f,\qquad W\ge 2m-X-2\log_2 H .
\end{equation}

\begin{lemma}\label{lem:static}
Under the preceding assumptions, including $G=O(N)$,
\[
 S_f\ge 2X+Z-o(N),\qquad G\ge 2m+X+Z-o(N).
\]
\end{lemma}
\begin{proof}
Cut the uses of every gate of fanout at least two, making those operand
positions external leaves. This partitions the gates into formula trees,
one for each reused root and one for the output.

\paragraph{Tracking singletons.}
Within each tree, pair up the globally single-use inputs, leaving at most
one unpaired. Orient each input by its path signs to make the tree output
increasing in that oriented bit with the external leaves frozen. On any
accepted word, take each pair that disagrees in its oriented values.
If the tree output is one, allow the zero in the pair to rise. Otherwise
allow the one to fall. Any subset of these changes preserves every tree
output by monotonicity and then by induction in gate order. Thus at most
$\log_2 H$ pairs disagree on any accepted word. Each pair disagrees with
probability $1/2+o(1)$ by local uniformity. Since $\lfloor k/2\rfloor
\ge k/3$ for $k\ge2$, only $o(N)$ single-use inputs lie in trees with
two or more of them.

Discard those inputs and any remaining singleton at the output tree.
Each of the $T=X-o(N)$ tracked inputs has a distinct reused root. Its
path is \emph{active} if every sibling passes along the path to that root.
On each accepted word at most $\log_2 H$ tracked paths are inactive.
Indeed, arbitrary subsets of their inputs can be flipped while preserving
all roots, again freezing external leaves first and then using gate order.
An active root equals a fixed signed copy of its tracked input.

\paragraph{Sibling positions.}
Select the first sibling operand along every tracked path and also the
second if the first gate has fanout one. There are $P=X+Z-o(N)$ positions.
Follow edges from such a sibling backwards towards the inputs, stopping at
tracked roots. No route can meet an interior gate of a tracked path. Its
only forward use is along that path until the tracked root. In particular
none of the raw terminals encountered can be a tracked singleton.

Fix $K\ge2$. Call gates outside the tracked paths ordinary. A route is
successful if it meets $K$ ordinary gates or a gate of fanout $>K$,
including a tracked root of such fanout. We show that only $o(N)$
positions have no successful route, with $K$ fixed.

At such a position the stopped computation has fewer than $K$ ordinary
gates along each path. Substitute for each tracked terminal its signed
singleton. This gives a test on at most $2^K$ bits. The test cannot pass
identically. The distinct substituted bits are fresh and disjoint from
all raw terminals of the test, so an identity would still hold on
replacing these bits by the actual root values. The gate testing the
sibling could then be bypassed. Thus the substituted test fails with
probability at least $2^{-2^K-1}$ for all sufficiently large $N$.

At most $2\log_2 H$ actual tests fail on an accepted word. Changing
the inactive root values to their signed singletons can spoil at most
$K^{K+2}\log_2 H$ more tests among the positions under consideration.
Indeed, every forward path from such a terminal to a tested edge in
these computations has bounded length and fanout at most $K$ up to
that edge. Comparing the two failure counts in expectation proves the
claim.

\paragraph{Charging the routes.}
Choose one successful route for every remaining position. Grow their
union one at a time, stopping on first meeting a visited gate, first
meeting a gate of fanout $>K$, or reaching $K$ ordinary gates.
The initial sibling edge is retained even if its source was already visited.
The number of new endpoints is $O(G/K)$ with an absolute constant.
There are at most $2G/K$ high-fanout gates, and any other new endpoint
requires $K$ fresh ordinary gates.

Let $V$ be the visited ordinary gates and $Q$ the visited tracked roots.
Every member of $Q$ has high fanout. Count selected edges in their forward
direction. There are at least
\[
  P-o(N)+|V|+|Q|-O(G/K)
\]
distinct edges. The initial edges have different operand positions entering
tracked paths. Every newly visited gate except a new endpoint receives a
further edge entering an ordinary gate, distinct even when its source
has already been visited. All selected edges have sources in $V\cup Q$.
Consequently the surplus there is at least $P-o(N)-O(G/K)$.
Each of the other $T-|Q|$ tracked roots contributes at least one surplus.
Since $|Q|=O(G/K)$, first taking the limit for fixed $K$ and then letting
$K$ grow gives $S_f\ge P+T-o(N)$. Equation~\eqref{eq:wire} finishes the proof.
\end{proof}

\section{What a restriction deletes}
We use simultaneous pinning and pairwise overlap accounting as in
Thistlethwaite~\cite[Proposition 7.3]{thist}. The extra credit at a
single-use input depends on the fanout of its immediate gate.

\begin{lemma}\label{lem:loss}
Under the hypotheses of Lemma~\ref{lem:static}, mark live inputs with
pairwise independent indicators of common mean $\delta$. Pin each marked
input to a fair value independent of the marks. If $G'$ is the minimum
size after restriction, then
\[
 \E G'\le G-\delta(5m-G)+6G\delta^2+o(N).
\]
The deletions counted below have indicators on at most four input
positions per gate, with each position used by at most four indicators.
\end{lemma}
\begin{proof}
Choose claims before drawing the marks. A claim is paid when the variable
is pinned and, if required, has its specified value. Omit unused variables
and the at most two variables directly feeding the output gate. This
loses $o(N)$ from the lower estimate.
\begin{itemize}
\item For at least three uses choose three immediate gates. Each is
removed on either value, by propagation or bypass.
\item For two uses claim both immediate gates. If possible choose
distinct consumers, one per immediate gate. Claim a consumer when its
parent is forced constant. This adds one in conditional expectation.
Neither consumer can be an immediate gate of the same variable by
nonadjacency.

The only exception is a sole common consumer. If the forcing values
differ, this consumer always disappears when the variable is pinned.
If they agree, the two parents and their consumer have constant output
on one setting. On the other setting the output is a binary operation
on the two remaining signed operands. Neither operand can depend on
either parent, by sole use and acyclicity. Use one gate for this
operation and one more to gate it with the appropriate literal, choosing
AND or OR according to the constant. This contradicts minimality.
\item For one use claim the immediate gate. Also claim two distinct
consumers when this gate is forced, or just one if it has a sole
consumer. The conditional mean is two, or $3/2$ for the $Z$ class.
\end{itemize}

The deletions hold simultaneously. In topological order each claimed gate
has a constant operand after substitution or has already become unnecessary.
A variable never claims the same gate twice. Each operand position can
contribute a raw variable or up to two raw variables of its immediate
parent. Thus there are at most four candidates per gate. Each pair can
both claim it with probability at most $\delta^2$. Since
$k-1\le\binom{k}{2}$ for $k\ge1$, the expected overcount is at most
$6G\delta^2$. Each input enters at most four claims. The expected number
of distinct claimed gates is at least
\begin{equation}\label{eq:loss}
 \delta(3m-X-Z/2)-6G\delta^2-o(N)
 \ \ge\ \delta(5m-G)-6G\delta^2-o(N),
\end{equation}
where the last step uses Lemma~\ref{lem:static}.
\end{proof}

\section{A supply of inexpensive tables}

We give an exponentially accurate approximation to independent fair bits
on small coordinate sets. The linear independence test is the unique
neighbor argument of Siegel, as presented in Thorup~\cite[Lemma 2 and
Appendix A]{thorup}. Here we only need a failure estimate for each fixed
set, and must fit the resulting tables in the inner circuit budget.

\begin{lemma}\label{lem:law}
Let $h=\log_2 s$ and $t=\lfloor a u\rfloor$ for a fixed $0<a<1$.
There is a distribution of tables of inner cost $o(s)+O(nt+t^2/h+t)$
whose restriction to any $j\le t$ distinct addresses is within $2^{-3t}$
in total variation of $j$ independent fair bits. The constants in the
cost bound are independent of $a$ for sufficiently large $n$ depending on $a$.
\end{lemma}
\begin{proof}
Put $q=\lceil\log_2(4t)\rceil$. In each of $2t$ independent rounds
apply a uniform binary $q$ by $n$ matrix to the address and read a
fresh table of $2^q$ independent fair bits at the resulting index. The
output is the sum of these reads over $\F_2$.

Fix $j$ addresses. In the matrix over $\F_2$ mapping the random
data bits to these outputs, a row selects one column per round. For
each nonempty subset of rows, designate one member. Its index in a
round collides with another index in the subset with probability at
most $(j-1)2^{-q}\le1/4$. A unique index precludes a zero row sum.
A union bound over subsets gives rank failure probability at most
$2^t4^{-2t}=2^{-3t}$. Full row rank makes the outputs uniform
conditionally on the matrices.

For the cost, $h\le n$ eventually and $\log_2 t=\Theta(h)$ since
$\sqrt s\le u\le\sqrt{sh}$. Decode all subset parities in each chunk
of at most $\lfloor h/2\rfloor$ inputs by extending smaller subsets.
This costs $O((n/h)\sqrt s)=o(s)$, with at most four gates per XOR.
The $O(th)$ linear forms then cost $O(nt)$ in all.
Each table lookup costs $O(2^q/q)$ by the grouping method of
Lupanov~\cite{lupanov}. Split the table into rows of $C$ columns,
with $C$ a power of two between $q^2$ and $2q^2$.
Decode row and column indicators by extending prefixes. Group columns
in sets of at most $\lfloor q/2\rfloor$ and precompute all subset
disjunctions within each group. This costs $O(2^q/C+C+q+C2^{q/2})$.
Within each row combine one disjunction per group and mask by the row
indicator. Combine over rows for total cost $O(2^q/q)$.
Summing the lookup costs and forming the final parity gives the claim.
\end{proof}

The following density increment is related to density restoration in
G\"o\"os, Pitassi and Watson~\cite[Lemma 5]{gpw}. We control only small
cylinders and keep a lower bound on the mass of a specified event.

\begin{lemma}\label{lem:bias}
Suppose the probability of each pattern on $j\le t$ designated bits of
a random word is at most $(1+o(1))2^{-j}$ uniformly, where $t\to\infty$.
Let $B$ be any event of probability $2^{-p}$ on the underlying space
with $p=o(t)$. There is a specification of $r=o(t)$ bits such that
its intersection with $B$ has probability at least $2^{-p-r}$ and,
conditional on that intersection, the other bits are locally uniform.
\end{lemma}
\begin{proof}
Choose integers $k\to\infty$ so slowly that $k^2(p+1)=o(t)$.
Start by conditioning on $B$. If any $j\le k$ unfixed coordinates
have distance from uniform greater than $1/k$, the sum of the positive
probability deviations shows that some pattern has conditional
probability greater than $(1+1/k)2^{-j}$. Specify it and continue.
After $b$ steps on $r$ bits the intersection has probability at least
$2^{-p-r}(1+1/k)^b$. The unconditional cylinder has probability at most
$(1+o(1))2^{-r}$ while $r\le t$. These bounds are incompatible at
$b=\lceil 3k(p+1)\rceil$, which would still use only $o(t)$ bits.
At termination all the required marginal distances tend to zero.
\end{proof}
\section{Iterating while retaining acceptance}
\begin{proof}[Proof of Theorem~\ref{thm:main}]
Suppose that along a subsequence the supremum size is at most
$(5/2-\varepsilon)N$ for some fixed $\varepsilon>0$, with success at
least $2^{-o(u)}$ on every positive instance.  Choose a positive integer
$b$ and then a positive integer $T$ so that
\[
  \delta=2^{-b},\qquad 18\delta<\varepsilon/2,\qquad
  (\varepsilon/2)(1+\delta)^T>5/2.
\]
We use mask overlays and a bounded number of descent steps as in
Thistlethwaite~\cite[Section~3.2 and Theorem~7.4]{thist}.  Here we
must also ensure that the chosen circuit continues to accept enough
completions after each step.

\medskip\noindent\textbf{A distribution of positive instances.}
Draw $M=1+(b+1)T$ independent tables from Lemma~\ref{lem:law} with
$h=\log_2 s$ and $t=\lfloor au\rfloor$ for a small fixed $a>0$.
Each of $T$ successive layers uses $b$ tables to mark a row if all
$b$ bits there vanish, and one more table to supply a value at that
row.  The word $Y$ takes its bit at each row from the first layer
marking it, or from the last independent table if no layer marks it.
The selectors cost $O(M)$ gates.  Each table costs
$o(s)+O(nt+t^2/h+t)$, where $nt\le as$ and $t^2/h\le a^2s$.
Since $M$ is fixed, we can choose $a$ so that every resulting word
has inner cost at most $s$ for all large $n$.  We have $t\to\infty$
and $t=o(N)$.

On any $q\le t$ distinct rows, the joint law of the tables has total
variation distance at most $M2^{-3t}$ from independent fair bits, by
the product bound.  The same estimate holds for the original law of
any suffix of unused tables.  Fix a prefix of whole layers.  On any
$q$ rows left unmarked by the prefix, the ideal independent bits give
independent fair output bits, by first exposing all the masks.
Consequently every prescribed pattern on these rows has probability
at most
\[
  2^{-q}+M2^{-3t}\le (1+o(1))2^{-q}
\]
under the suffix law, uniformly in the prefix, rows and pattern.

There are finitely many words at each $n$, so almost every circuit
outcome rejects all words of cost above $S$ simultaneously.  Averaging
over outcomes and $Y$ gives a sound deterministic circuit $C$ accepting
$Y$ with probability at least $2^{-o(t)}$, since $t=\Theta(u)$.
Listing descriptions of inner circuits bounds the number of words
accepted by $C$ by $2^{O(S\log_2 S)}=2^{o(N)}$.  Every restriction
inherits this bound since inserting the fixed bits maps its accepted
words injectively into those of $C$.

\medskip\noindent\textbf{Concentration for one layer.}
Consider a fixed minimized restriction with $m=\Omega(N)$ live rows
and $G\le 3N$ gates satisfying the hypotheses of
Lemma~\ref{lem:static}.  Make the choices of Lemma~\ref{lem:loss}
before exposing the next layer, selecting just three immediate gates
for any row with at least three uses.  Write $I_g$ for the indicator
that gate $g$ is counted at least once.  Under the ideal law of
independent fair bits, each mark has probability $\delta$ and its
value bit is independent and fair.  Thus \eqref{eq:loss} gives
\[
  \sum_g \E_{\mathrm{ideal}} I_g
  \ge \delta(5m-G)-6G\delta^2-o(N).
\]
Each indicator involves at most four rows, and each row occurs in
at most four indicators.  Joining indicators that share a row gives
a graph of maximum degree at most twelve.  A greedy coloring partitions
them into at most thirteen classes with disjoint row sets within each.

Put $X_g=I_g-\E_{\mathrm{ideal}}I_g$.  If
$|\sum_g X_g|>\eta N$ for fixed $\eta>0$, some class has absolute
sum greater than $\eta N/13$.  Its size is then at least $\eta N/13$
and its mean has magnitude greater than $\eta/39$, since $G\le3N$.
For each class of sufficient size, sample $\lfloor t/4\rfloor$ members
uniformly without replacement, independently of the layer.  Conditional
on any realized class with such a deviation, the sample mean has
magnitude greater than $\eta/78$ with probability at least $1/2$
eventually, by the variance bound $O(1/t)$ for sampling bounded values
without replacement.  For each fixed sample the ideal variables are
independent, centered and bounded, so Hoeffding's inequality bounds
this probability under the ideal layer law by $\exp(-\Omega_\eta(t))$.
The sample uses at most $t$ rows, hence the actual layer law adds at
most $M2^{-3t}$ to that bound.  Averaging over samples and summing over
classes gives
\[
  \Pr\bigl(|\textstyle\sum_g X_g|>\eta N\bigr)
  \le \exp(-\Omega_\eta(t)).
\]
The same sampling argument with one class of single-row indicators
gives this bound for a deviation of more than $\eta N$ in the number
of live marks from $\delta m$.

\medskip\noindent\textbf{Choosing a prefix.}
After $j$ layers we keep $C$ restricted by the pins so far and by
some extra coordinate assignments.  Let $m$ count all remaining rows
and $G$ be the minimum size for this restriction.  Under the independent
law of the unused tables, let $B$ be the event that $C$ accepts $Y$
and $Y$ agrees with every extra assignment.  The original rule for
$Y$ still applies even on those extra rows.  We maintain
\[
   m=(1-\delta)^jN+o(N),\qquad \Pr(B)\ge 2^{-o(t)}.
\]
This holds at $j=0$.  Suppose $j<T$.  The pattern bound for the
suffix applies on all live rows.  Since $-\log_2\Pr(B)=o(t)$,
Lemma~\ref{lem:bias} lets us fix $r=o(t)$ further live bits so that
the law of the remaining bits given the strengthened event $B'$ is
asymptotically uniform on every fixed number of rows, uniformly in
their choice.  Each selected pattern has conditional probability at
least its uniform mass, whence
$\Pr(B')\ge 2^{-r}\Pr(B)=2^{-o(t)}$.
Restrict the circuit accordingly and minimize again with the tie
breaking of Lemma~\ref{lem:static}.  Now $m_*=m-r$ and $G_*\le G$.
On $B'$ the remaining word is accepted by this restriction, giving
the required law for the deletion estimate.

Expose the next layer under its original law.  For each fixed
$\eta>0$ the probability that either concentration bound fails is
$o(\Pr(B'))$.  Taking $\eta$ to zero sufficiently slowly preserves
this estimate.  The exceptional layers therefore contribute at most
$o(\Pr(B'))$ to the average of $\Pr(B'\mid\text{layer})$.  Some
nonexceptional layer has conditional probability at least $\Pr(B')/2$.
Adjoin that entire layer to the prefix and pin only the live rows it
marks.  Agreement on extra rows is already included in $B'$, even
when this layer marks one of them.  With the layer fixed, $B'$ becomes
the new event under the independent law of the remaining suffix.
Its probability meets the invariant, and the new live count is
$m_{\mathrm{next}}=(1-\delta)m_*+o(N)$ as required.

\medskip\noindent\textbf{Descent.}
All counted deletions hold simultaneously.  With $D=G-(5/2)m$,
the chosen layer therefore gives
\begin{align*}
 G_{\mathrm{next}} &\le G_*-\delta(5m_*-G_*)+6G_*\delta^2+o(N),\\
 D_{\mathrm{next}} &\le (1+\delta)(G_*-(5/2)m_*)+18\delta^2N+o(N)\\
 &\le (1+\delta)D+18\delta^2N+o(N),
\end{align*}
using $G_*\le 3N$ and $r=o(N)$.  Starting from
$D_0\le-\varepsilon N$ and iterating a fixed $T$ times yields
\[
 D_T\le -\varepsilon(1+\delta)^T N
       +18\delta\bigl((1+\delta)^T-1\bigr)N+o(N)
     \le -(\varepsilon/2)(1+\delta)^T N+o(N).
\]
This contradicts $D_T\ge -(5/2)N$ by the choice of $T$.
Finally, if no fixed $c>0$ worked for a given $\lambda<5/2$,
we could choose increasing $n$ with size below $\lambda N$ and
success at least $2^{-u/k}$ for successive integers $k\to\infty$.
This is precisely a forbidden subsequence.
\end{proof}

\section*{AI assistance}
AI tools contributed to proof development, literature searches and drafting.
Separate AI agents reviewed the mathematical arguments. These reviews are
informal and do not constitute external peer review or a formal verification
of the theorems.


\begin{thebibliography}{99}
\raggedright
\bibitem{art} U.~Artsemyeu.
A super-$2N$ De Morgan circuit lower bound for the Minimum Circuit Size Problem.
\href{https://hexagonmath.org/2612.02342v2}{Hexagon 2612.02342v2}, 2026.
\bibitem{cap} D.~Cappello.
A stronger De Morgan circuit bound for the Minimum Circuit Size Problem.
\href{https://hexagonmath.org/2612.06899v1}{Hexagon 2612.06899v1}, 2026.
\bibitem{gpw} M.~G\"o\"os, T.~Pitassi and T.~Watson.
Query-to-communication lifting for BPP.
\emph{FOCS}, 132--143, 2017.
\href{https://doi.org/10.1109/FOCS.2017.21}{doi:10.1109/FOCS.2017.21}.
\bibitem{lupanov} O.~B.~Lupanov.
On a method of circuit synthesis.
\emph{Izvestiya VUZ, Radiofizika} \textbf{1} (1958), 120--140. In Russian.
\bibitem{thist} T.~Thistlethwaite.
Unrestricted circuit lower bounds beyond $2N$ for exact sparse MCSP and Gap-MCSP.
Preprint, v3, 2026.
\href{https://doi.org/10.83249/7hgq-hs18}{doi:10.83249/7hgq-hs18}.
\href{https://github.com/cubicexpression/gap-mcsp-beyond-2n/tree/47f5da42d6b698201ffdb2227611986ec1cb7fb7}{Manuscript and Lean sources}.
\bibitem{thorup} M.~Thorup.
Simple tabulation, fast expanders, double tabulation, and high independence.
\emph{FOCS}, 90--99, 2013. \href{https://doi.org/10.1109/FOCS.2013.18}{doi:10.1109/FOCS.2013.18}.
\href{https://arxiv.org/abs/1311.3121v2}{arXiv:1311.3121v2}.
\bibitem{wittcop} J.~A.~Wittcop.
\href{https://www.academia.edu/180415409/2N_Circuit_Lower_Bounds_for_the_Minimum_Circuit_Size_Problem}{$2N$ circuit lower bounds for the minimum circuit size problem}.
Manuscript, November 2026.
\end{thebibliography}
\end{document}